\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\allowdisplaybreaks[2]
\newcommand{\proofloc}[2]{\hyperref[#1]{#2, p.~\pageref*{#1}}}
\newcommand{\place}[1]{\phantomsection\label{#1}}
\newcommand{\currentheading}{}
\newtheorem*{statement}{\currentheading}
\newcommand{\startresult}[1]{\renewcommand{\currentheading}{#1}\begin{statement}}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\smallheading}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\itemline}[1]{\par\smallskip\noindent\hangindent=1.7em\hangafter=1\makebox[1.7em][l]{#1}\ignorespaces}
\newcommand{\entry}[3]{\noindent\hangindent=3em\hangafter=1\makebox[3em][l]{\if\relax\detokenize{#2}\relax\else\hyperref[#1]{#2}\fi}\hyperref[#1]{#3}\nobreak\leaders\hbox to .65em{\hss.\hss}\hfill\nobreak\hspace{.4em}\pageref{#1}\par}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={All fixed moments of the Haar permanent and the law of a square block},pdfsubject={Haar unitary, permanent, matrix ball, boson sampling, moment asymptotics}}
\title[Moments of the Haar permanent]{All fixed moments of the Haar permanent and the law of a square block}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{December 2026}
\subjclass[2020]{Primary 60B20, 15A15; Secondary 60F05, 81P68}
\keywords{Haar unitary, permanent, matrix ball, boson sampling, moment asymptotics}
\begin{document}
\begin{abstract}
For a Haar unitary of order \(n\), the squared modulus of the permanent, multiplied by \(\binom{2n-1}{n}\), has limiting moment \(t!\) for every fixed positive integer \(t\). This proves the fixed-order conjecture of Hunter-Jones. The main estimate is the sharp bound \(|\operatorname{per}Z|^2\det(I-Z^*Z)\le4^{-t}\) for complex contractions of order \(t\). We determine the equality cases.

For a specified square block of order \(n\) in a Haar unitary of order \(M\), with \(M/n\to c<\infty\), the normalized permanent converges in total variation to a complex Gaussian with an independent lognormal variance. At \(c=1\) this variance is constant. All fixed moments of the intensity converge to the moments of the limiting law for \(1\le c\le3/2\). Above a finite critical ratio all sufficiently high fixed moments grow exponentially.
\end{abstract}
\maketitle
\advance\abovedisplayskip by -1pt
\advance\belowdisplayskip by -1pt
\section*{Introduction}\label{opening}
The determinant of a unitary matrix has modulus one. Replacing the signs in its expansion by plus signs leaves an amplitude whose second moment is the reciprocal of the dimension of the \(n\)th symmetric power of \(\mathbb C^n\). Does division by the resulting standard deviation give a Gaussian?

There are two questions here. A distributional limit describes a typical value. A high moment may depend on a region whose probability tends to zero. For the full matrix the answers agree, but for a block they can differ. Nezami's duality exchanges the order of the moment with the size of the block. After the exchange one integrates over a matrix ball of fixed dimension. The maximizing set consists of one torus for each permutation. The contribution of a single torus explains the factorial in the conjecture.
\Needspace{8\baselineskip}\section*{Contents}
{\small\setlength{\parindent}{0pt}
\entry{partI}{I}{\textsc{The moment conjecture and the matrix ball}}
\entry{b2}{}{The Hunter-Jones conjecture}
\entry{b3}{I.1}{A quadratic exponential bound on independent phases}
\entry{b4}{I.2}{A sharp permanent inequality}
\entry{b5}{I.3}{Reducing the order-\(t\) moment to a fixed matrix ball}
\entry{b6}{I.4}{Each torus contributes one unit of the normalized moment}
\entry{b7}{I.5}{The rare configurations selected by high powers}
\entry{b8}{I.6}{A transition in the higher moments of fixed square blocks}
\entry{partII}{II}{\textsc{The distribution of a specified block}}
\entry{b13}{II.1}{The law for a specified square block}
\entry{b14}{II.2}{The fourth moment and its low-frequency part}
\entry{b15}{II.3}{The fluctuation retained by averaging}
\entry{b16}{II.4}{The Gaussian fluctuation on top of the scale}
\entry{b17}{II.5}{Total variation by an exponential identity}
\entry{question}{}{Open question}
\entry{references}{}{References}}
\Needspace{12\baselineskip}
\section*{Table of results}
\begingroup\small
\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.17}
\noindent\begin{tabularx}{\linewidth}{@{}L{.238\linewidth}>{\raggedright\arraybackslash}X L{.216\linewidth}@{}}
\toprule
Hypotheses & Conclusion & Statement and proof\\ \midrule
Haar \(U(n)\), fixed \(t\) & The limiting \(t\)th moment of the normalized intensity is \(t!\). & \hyperref[All-fixed9]{I, Theorem 1}\newline\proofloc{All-fixed79}{Proof}\\
\(Z^*Z\preceq I_t\) & The sharp permanent bound has equality precisely at scaled monomial unitaries. & \hyperref[All-fixed45]{I, Theorem 2}\newline\proofloc{All-fixed52}{Proof}\\
\(M/n\to c<\infty\) & The variance mixture gives the limit in total variation, including the full unitary. & \hyperref[Haar15]{II, Theorem}\newline\proofloc{Haar98}{Proof}\\
Determinantal count law & The probability of all ones is bounded by \(2^{-t}\) times the square root of the parity bias. & \hyperref[All-fixed65]{I, Corollary 2.1}\newline\proofloc{All-fixed69}{Proof}\\
Fixed square blocks & The critical ratio lies between \(3/2\) and the root of \((1+c)\log(1+c)-c\log c=2\). & \hyperref[All-fixed148]{I, Theorem 3}\newline\proofloc{All-fixed191}{Proof}\\
\bottomrule
\end{tabularx}\par\endgroup
\smallskip\noindent{\small Section and equation numbers without a part designation refer to the current part.}\par

\Needspace{10\baselineskip}\section*{Part I. The moment conjecture and the matrix ball}\label{partI}
\Needspace{6\baselineskip}
\section*{The Hunter-Jones conjecture}\label{b2}

For \(U\) Haar on \(U(n)\) let \(D_n=\binom{2n-1}n\).

\par\Needspace{6\baselineskip}\place{All-fixed9}
\par\Needspace{5\baselineskip}\startresult{Theorem 1}
For every fixed positive integer \(t\),
\[
\mathord{\displaystyle
D_n^t\,\mathbb E|\operatorname{per} U|^{2t}
\ \longrightarrow\ t! .}           \tag{1}
\]
Consequently \(D_n|\operatorname{per}U|^2\) tends in law and in all fixed positive moments to a mean-one exponential. The amplitude \(\sqrt{D_n}\operatorname{per}U\) tends to the standard proper complex Gaussian. The \hyperref[Haar15]{theorem in Part II} establishes convergence in total variation, and gives a separate result for specified blocks with a positive fraction of unused modes.
\end{statement}

This is the fixed-order statement of Hunter-Jones's conjecture as recorded in Nezami, Conjecture 1.10~\cite{ref1}. The case \(t=2\) was proved by Kolarovszki, Kaposi, Zimborás and Oszmaniec in Proposition 14 of \cite{ref2}. The proof below uses Nezami, Corollary 1.8~\cite{ref1}, a sharp inequality for arbitrary complex contractions, and a fixed-dimensional Laplace integral. Throughout, \(t\) is fixed before \(n\) tends to infinity.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.1.\enspace A quadratic exponential bound on independent phases}{I.1. A quadratic exponential bound on independent phases}}\label{b3}

Let \(\xi\in\mathbb C^t\) have independent entries uniform on the unit circle. If \(C=C^*\), \(I-2C\succ0\), and \(C_{ii}\ge-1/2\) for all \(i\), then
\[
\mathbb E e^{\xi^*C\xi}
\le\det(I-2C)^{-1/2}.                   \tag{2}
\]
Equality holds only at \(C=0\).

Write \(C=\left(\begin{smallmatrix}b&u^*\\u&A\end{smallmatrix}\right)\) and \(\xi=(\xi_1,\eta)\). The one-circle integral is
\[
\mathbb E_{\xi_1}e^{2\Re(\bar\xi_1 y)}
=\sum_{\ell\ge0}\frac{|y|^{2\ell}}{(\ell!)^2}
\le e^{|y|^2},
\]
strict for \(y\ne0\). Since \(-1/2\le b<1/2\), one has \(e^b\le(1-2b)^{-1/2}\) and \(2/(1-2b)\ge1\). Thus
\[
\mathbb E e^{\xi^*C\xi}
\le (1-2b)^{-1/2}
\mathbb E_\eta\exp\!\left(\eta^*
\left(A+\frac{2uu^*}{1-2b}\right)\eta\right).
\]
The new matrix has diagonal at least \(-1/2\). Subtracting twice this matrix from the identity gives exactly the Schur complement of the first pivot of \(I-2C\). Induction proves (2). Equality forces \(b=0\) and \(u=0\), since otherwise either the scalar bound or the circle average is strict on a set of positive measure. Iterate this argument.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.2.\enspace A sharp permanent inequality}{I.2. A sharp permanent inequality}}\label{b4}

\par\Needspace{6\baselineskip}\place{All-fixed45}
\par\Needspace{5\baselineskip}\startresult{Theorem 2}
For every complex \(t\)-by-\(t\) contraction \(Z\),
\[
\mathord{\displaystyle
|\operatorname{per} Z|^2\det(I-Z^* Z)\le 4^{-t}.}    \tag{3}
\]
Equality holds exactly at \(Z=2^{-1/2}DP\), with \(D\) diagonal unitary and \(P\) a permutation matrix.
\end{statement}

\par\Needspace{6\baselineskip}\place{All-fixed52}
If \(I-Z^*Z\) is singular the assertion is strict. Otherwise the coefficient formula for the permanent on the torus and the scalar maximum of \(s e^{-s^2}\) give
\[
\begin{aligned}
|\operatorname{per} Z|
&=\left|\mathbb E\prod_{i=1}^t\bar\xi_i(Z\xi)_i\right|
\le\mathbb E\prod_i |(Z\xi)_i|\\
&\le (2e)^{-t/2}\mathbb E e^{\xi^* Z^*Z\xi}
=2^{-t/2}\mathbb E e^{\xi^*(Z^*Z-I/2)\xi}\\
&\le 2^{-t}\det(I-Z^*Z)^{-1/2}.
\end{aligned}
\]
Equation (2) applies because \(I-2(Z^*Z-I/2)=2(I-Z^*Z)\) and the diagonal lower bound is automatic. Equality requires \(Z^*Z=I/2\) and \(|(Z\xi)_i|^2=1/2\) almost everywhere for every row. The nonconstant Fourier coefficients of each squared row modulus are \(Z_{ij}\overline{Z_{ik}}\), \(j\ne k\), so at most one entry per row can be nonzero. These are precisely the stated matrices, all of which attain equality.

\par\Needspace{6\baselineskip}\place{All-fixed65}
\par\Needspace{5\baselineskip}\startresult{Corollary 2.1 (parity of the determinant count law)}
Let \(A\) be a Hermitian positive semidefinite strict contraction of order \(t\). Consider the count vector with generating function
\[
\mathbb E_A z^K=\frac{\det(I-A)}{\det(I-A\operatorname{diag} z)}.
\]
\par\Needspace{6\baselineskip}\place{All-fixed69}
This law is obtained by sampling a proper complex Gaussian vector of covariance \(A(I-A)^{-1}\) and then independent Poisson counts with intensities given by the squared coordinates. Gaussian integration gives the displayed transform. Expanding the reciprocal determinant by complex Gaussian moments, or by the cycle expansion of its logarithm, gives the square-free coefficient \(\det(I-A)\operatorname{per} A\). At \(z_i=-1\) we obtain the total parity bias. Thus (3), with \(A^*A=A^2\), gives
\[
\mathord{\displaystyle
\Pr_A(K=\mathbf1)\le 2^{-t}
\sqrt{\mathbb E_A(-1)^{\sum_i K_i}} .}          \tag{3a}
\]
Equality holds exactly for \(A=I/\sqrt2\), because a positive semidefinite unitary must be the identity. In the eigenbasis the parity bias is also the probability that two independent samples of the diagonal geometric count vector agree, by multiplying \((1-a_i)/(1+a_i)\) over eigenvalues. This last interpretation uses the diagonal basis. The parity statement itself holds in every observation basis.
\end{statement}

\smallheading{Optical meaning.}
In a bipartite pair source with vacuum amplitude \(\det(I-Z^*Z)^{1/2}\) and pair creation exponential \(\exp(\sum_{ij}Z_{ij}a_i^\dagger b_j^\dagger)\), the probability of one particle in every mode on both sides is the left side of (3). The normalization follows by diagonalizing \(Z\) by local passive rotations and multiplying the two-mode geometric normalizations. The sharp optimum consists of independent matched pairs up to phases and a relabeling. This statement concerns that bipartite source with no displacement.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.3.\enspace Reducing the order-\(t\) moment to a fixed matrix ball}{I.3. Reducing the order-t moment to a fixed matrix ball}}\label{b5}\label{All-fixed79}

Nezami's moment-size duality states for \(k,t\le n\) that the \(2t\)-th absolute moment of the permanent of the upper-left \(k\)-by-\(k\) block of Haar \(U(n)\) is the \(2k\)-th absolute moment for the \(t\)-by-\(t\) block of the same ensemble. Take \(k=n\). For \(n\ge2t\), the latter block \(Z\) has density
\[
c_{n,t}\det(I-Z^*Z)^{n-2t}\,dZ,\qquad
c_{n,t}=\pi^{-t^2}\prod_{j=1}^t
\frac{\Gamma(n-j+1)}{\Gamma(n-j+1-t)}
\sim(n/\pi)^{t^2}
\]
on the open matrix ball, with planar Lebesgue measure per entry. To derive it, reveal columns in order. After the first \(j-1\) truncated columns \(V\), the next one is the image of a unit sphere in \(\mathbb C^{n-j+1}\) with compressed covariance factor \(I-VV^*\). Its density is the unit ball density \(\Gamma(n-j+1)(1-\|z\|^2)^{n-j-t}/(\pi^t\Gamma(n-j+1-t))\) after the square-root transformation, with Jacobian \(\det(I-VV^*)^{-1}\). The determinant lemma telescopes the conditional factors to the asserted density.

Thus, writing \(B(Z)=|\operatorname{per}Z|^2\det(I-Z^*Z)\),
\[
\mathbb E|\operatorname{per}U|^{2t}
=c_{n,t}\int_{Z^*Z<I} B(Z)^n\det(I-Z^*Z)^{-2t}dZ.          \tag{4}
\]
By Theorem 2 the maximizing set consists of \(t!\) disjoint compact phase tori. Outside fixed disjoint small open neighborhoods of these tori the integral is exponentially negligible relative to \(4^{-nt}\) up to polynomial factors. Indeed on the closed complement \(B\le4^{-t}(1-\epsilon)\) by compactness. Write the integrand as \(B^{n-2t}|\operatorname{per}Z|^{4t}\) before estimating there, to avoid a singular boundary factor.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.4.\enspace Each torus contributes one unit of the normalized moment}{I.4. Each torus contributes one unit of the normalized moment}}\label{b6}

By column permutations the \(t!\) contributions agree. Near the identity torus write
\[
Z=2^{-1/2}\operatorname{diag}(e^{i\theta_i})(I+W),
\qquad W_{ii}=x_i\in\mathbb R,\quad W_{ij}\in\mathbb C\quad(i\ne j).
\]
These coordinates are unique up to the periodic choice of angles, because the phases are those of the nonzero diagonal entries. Polar coordinates on the diagonal and rotation of the remaining entries give
\[
dZ=2^{-t^2}\prod_i(1+x_i)\prod_i dx_i d\theta_i
\prod_{i\ne j}d^2 W_{ij}.
\]
The integrand is phase independent. The permanent to second order contains the identity permutation and single transpositions only. Consequently
\[
\begin{aligned}
2\log|\operatorname{per}(I+W)|
&=2\sum_i x_i-\sum_i x_i^2
+2\Re\sum_{i<j} W_{ij}W_{ji}+O_t(\|W\|^3),\\
\log\det(I-W-W^*-W^*W)
&=-2\sum_i x_i-2\operatorname{Tr} W^*W
-\Re\operatorname{Tr} W^2+O_t(\|W\|^3).
\end{aligned}
\]
The transposition terms cancel the corresponding off-diagonal terms of the trace. Hence
\[
\log(4^t B(Z))=-4\sum_i x_i^2
-2\sum_{i\ne j}|W_{ij}|^2+O_t(\|W\|^3).       \tag{5}
\]
All normal directions are strictly negative. Shrink the fixed neighborhood so the quadratic decay dominates the remainder. At \(W=0\) the smooth determinant weight in (4) is \(2^{2t^2}\). Rescaling by \(n^{-1/2}\) in the normal directions and using Gaussian domination yields the contribution of this one torus, including \(c_{n,t}\), asymptotic to
\[
\begin{aligned}
&(n/\pi)^{t^2}\,4^{-nt}\,2^{2t^2}\,2^{-t^2}(2\pi)^t
\left(\frac{\sqrt{\pi}}{2\sqrt n}\right)^t
\left(\frac{\pi}{2n}\right)^{t(t-1)}
\\ &\hspace{20mm}
=4^{-nt}(2\sqrt{\pi n})^t
\ \sim\ D_n^{-t}.
\end{aligned}
\]
The last equivalent uses \(D_n=\binom{2n}n/2\). Summing the tori gives (1). The exponential distribution is moment determinate, and any fixed positive fractional power is uniformly integrable by a larger integer moment. A Haar row phase is uniform, giving the circular amplitude conclusion. This also explains why proving only a distributional Gaussian limit would have left a real gap in (1).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.5.\enspace The rare configurations selected by high powers}{I.5. The rare configurations selected by high powers}}\label{b7}

The same proof identifies a conditional law. Tilt the Haar \(t\)-block by \(|\operatorname{per}Z|^{2n}\), normalized to integrate to one. Its mass tends to the union of the neighborhoods above. The limiting permutation is uniform, the diagonal phases in the matching are uniform and independent, and after removing the permutation and row phases the variables \(\sqrt n\,x_i\) and \(\sqrt n\,W_{ij}\) converge jointly to independent real normals of variance \(1/8\) and proper complex normals of mean squared modulus \(1/2\), respectively. Equation (5) and the same dominating Gaussian give this joint assertion. It describes the fixed-dimensional dual integral. It does not identify the entries of the original large matrix under a permanent tilt.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{I.6.\enspace A transition in the higher moments of fixed square blocks}{I.6. A transition in the higher moments of fixed square blocks}}\label{b8}

Let \(M\ge n\), \(M/n\to c\in[1,\infty)\), and \(D_{M,n}=\binom{M+n-1}n,\ X_{M,n}=D_{M,n}|\operatorname{per}U_{[n],[n]}|^2\). The distributional limit from \hyperref[Haar15]{the theorem in Part II} is \(L E\), with \(\mathbb E L^2=(c+1)^2/(4c)\) and \(E\) an independent mean-one exponential.

\par\Needspace{6\baselineskip}\place{All-fixed148}
\par\Needspace{5\baselineskip}\startresult{Theorem 3}
There exists a constant \(c_*\) satisfying
\[
\frac32\le c_*\le c_0,\qquad
(1+c_0)\log(1+c_0)-c_0\log c_0=2 ,
\]
with the following properties.
\end{statement}

\itemline{\(\bullet\)}
For \(1\le c<c_*\), and also at \(c=3/2\), every fixed integer \(t\ge1\) satisfies
\[
\mathbb E X_{M,n}^t\longrightarrow
t!\left(\frac{(1+c)^2}{4c}\right)^{t(t-1)/2}.           \tag{6}
\]
\itemline{\(\bullet\)}
For \(c>c_*\), all sufficiently high fixed integer moments grow exponentially in \(n\), even though the same total variation limit \(LE\) still holds. The first and second moments continue to match that law.

The proof characterizes \(c_*\) by a family of finite matrix maxima. It leaves its exact location open.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{I.6.1.\enspace A strengthened phase estimate}{I.6.1. A strengthened phase estimate}}\label{b9}

For \(1\le b\le3/2\) and Hermitian \(C\) with \(C_{ii}\ge-1/2,\ I-2C/b\succ0\) we have
\[
\mathbb E e^{\xi^* C\xi}\le\det(I-2C/b)^{-b/2},            \tag{7}
\]
with equality only for \(C=0\). In the induction for (2), let the first diagonal entry be \(h\). It is enough to prove
\[
e^h\sum_{\ell\ge0}\frac{x^\ell}{(\ell!)^2}
\le (1-2h/b)^{-b/2}\exp(\alpha x),
\qquad \alpha=\frac{2}{b-2h},\quad x\ge0.             \tag{8}
\]
Indeed the new matrix is \(A+\alpha uu^*\), the required Schur update. For \(\alpha\ge1\) the old proof works by \(-\log(1-s)\ge s\). For \(\alpha<1\) write \(d=-h\), \(a=1-\alpha\). Here \(0<d\le1/2,\ 0<a\le1/5\), and
\[
a\le\frac{2d-1/2}{3/2+2d}\le\frac25 d .
\]
The last inequality follows by expanding the quadratic on \(0\le d\le1/2\). Since \(\ell!\ge2^{\ell-1}\) for \(\ell\ge1\), the series is at most \(2e^{x/2}-1\). Maximizing its logarithm minus \((1-a)x\) on \(x\ge0\) gives
\[
(1-2a)\log(1-2a)-2(1-a)\log(1-a)\le\tfrac53 a^2 .
\]
Indeed its derivative in \(a\) is \(2\log((1-a)/(1-2a))\le(10/3)a\). The available scalar logarithmic slack in (8) is
\[
d-\frac b2\log(1+2d/b)\ \ge\ \frac{d^2}{b+2d}
\ \ge\ \tfrac25 d^2>\tfrac53a^2 .
\]
This proves (8) strictly in that case. The same equality argument as before proves (7).

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{I.6.2.\enspace A monotone variational problem}{I.6.2. A monotone variational problem}}\label{b10}\label{All-fixed191}

For a complex \(t\)-by-\(t\) matrix \(W\) with \(W^*W\preceq (1+b)I\), put
\[
J_b(W)=|\operatorname{per}W|^2
\det\left(I+\frac{I-W^*W}{b}\right)^b ,
\qquad m_t(b)=\max_W J_b(W).                               \tag{9}
\]
All monomial unitaries give one. For \(b\le3/2\), the torus coefficient formula and the scalar maximum of \(s e^{-s^2/2}\) give
\[
|\operatorname{per}W|
\le\mathbb E\exp\big(\xi^*(W^*W-I)\xi/2\big)
\le\det\left(I+\frac{I-W^*W}{b}\right)^{-b/2}.
\]
Thus \(m_t(b)=1\) with equality only at the monomial unitaries. A singular determinant in (9) gives zero.

Each scalar function \(b\log(1+z/b)\) for \(b+z>0\) increases in \(b\), strictly if \(z\ne0\), by differentiation. The domains increase too. Thus \(m_t\) is nondecreasing, and at an interior point with nonzero permanent the objective increases strictly unless \(W\) is unitary. For a unitary, \(|\operatorname{per} W|\le1\), with equality only at monomial unitaries by the row modulus equality argument of \S2. Also \(m_{t+1}\ge m_t\) by adjoining one diagonal entry equal to one. Define
\[
c_*=\inf\{ b\ge1:\ m_t(b)>1\ \text{for some finite }t\}.
\]
Below \(c_*\) the maximizers are exactly the monomial unitaries by strict increase. For the upper bound take \(W\) of rank one with all entries \(\sqrt{(1+b)t/(t+b)}/t\). The nonzero squared singular value is \((1+b)t/(t+b)\). Substitution into (9) and Stirling give
\[
\lim_{t\to\infty}t^{-1}\log J_b(W)
=(1+b)\log(1+b)-b\log b-2 .
\]
This is positive for \(b>c_0\). Thus \(c_*\) is finite.

\Needspace{6\baselineskip}
\subsection*{\texorpdfstring{I.6.3.\enspace The integral at general aspect ratio}{I.6.3. The integral at general aspect ratio}}\label{b11}

Use duality for the \(n\)-by-\(n\) block of Haar \(U(M)\) and the \(t\)-by-\(t\) block of the same group. Set \(b=M/n\), \(\gamma(b)=(1+b)\log(1+b)-b\log b\). Write \(Z=W/\sqrt{1+b}\). The exponentiated factor of the block integral is
\[
\big[|\operatorname{per}Z|^2\det(I-Z^*Z)^b\big]^n
= e^{-nt\gamma(b)} J_b(W)^n ,
\]
and the remaining determinant power is \(-2t\). Stirling gives
\(D_{M,n}\sim e^{n\gamma(b)}\sqrt{b/(1+b)}/\sqrt{2\pi n}\).
If \(m_t(c)>1\), a fixed small open set around an interior point already gives exponential growth for the normalized moment. The upper bound is exponential as well by \(|\operatorname{per}U_{[n],[n]}|\le1\). Monotonicity in \(t\) proves the high-moment assertion.

If \(c<c_*\) or \(c=3/2\), the only maximizing tori at the limiting ratio are the monomial unitaries. Compactness away from these tori in \(Z\)-coordinates gives a uniform strict gap for \(b\to c\). The singular boundary weight causes no difficulty by factoring out \(n-2t\) powers of the bracket, leaving \(|\operatorname{per}Z|^{4t}\det(I-Z^*Z)^{2t(b-1)}\), bounded on the closed ball. Near the identity write \(W=D(I+H)\) with real diagonal \(x_i\) of \(H\) and independent complex off-diagonal entries as coordinates. The quadratic part of \(\log J_b\) is
\[
-2(1+1/b)\sum_i x_i^2
-(1+1/b)\sum_{i\ne j}|H_{ij}|^2
+2(1-1/b)\Re\sum_{i<j}H_{ij}H_{ji}.
\]
The negative form is uniformly definite for \(b\) near any fixed \(c\). For each pair of off-diagonal complex coordinates the Gaussian integral is \(\pi^2 b/(4n^2)\) since the corresponding determinant is \((1+1/b)^2-(1-1/b)^2=4/b\). Thus the unnormalized contribution per torus is asymptotic to
\[
e^{-nt\gamma(b)}
\left(\frac{bn}{\pi}\right)^{t^2}
(1+b)^{-t^2}\left(\frac{1+b}{b}\right)^{2t^2}
(2\pi)^t
\left(\frac{\pi}{2(1+1/b)n}\right)^{t/2}
\left(\frac{\pi^2 b}{4n^2}\right)^{t(t-1)/2}.
\]
Multiplication by \(D_{M,n}^t\) and summation over the \(t!\) tori gives (6).

This proves a distinction between distributional convergence and higher-moment convergence inside a single family of random matrices. Above the transition the divergence is witnessed by a finite-dimensional region of the dual integral.

\Needspace{10\baselineskip}\section*{Part II. The distribution of a specified block}\label{partII}
\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.1.\enspace The law for a specified square block}{II.1. The law for a specified square block}}\label{b13}

Let \(U\) be Haar on \(U(M)\), \(B=U_{[n],[n]}\), \(M\ge n\), and suppose \(M/n\to c\in[1,\infty)\). Write \(D_{m,k}=\binom{m+k-1}k\). Define
\[
F=\sqrt{D_{M,n}}\,\operatorname{per} B,\qquad
w=\log\frac{(c+1)^2}{4c},\qquad
L=\exp(\sqrt w Z-w/2)
\]
where \(Z\) is a real standard normal. Let \(G\) be an independent standard proper complex Gaussian.

\par\Needspace{6\baselineskip}\place{Haar15}
\par\Needspace{5\baselineskip}\startresult{Theorem}
The law of \(F\) converges in total variation to the law of \(\sqrt L\,G\). In particular
\[
\mathord{\displaystyle
\sqrt{\binom{2n-1}{n}}\,\operatorname{per} U_n
\ \longrightarrow\ \mathcal N_{\mathbb C}(0,1)
\quad\text{in total variation}}
\]
for a full Haar unitary of order \(n\). This is the unitary question in Rivin, open problem 1~\cite{ref3}. It concerns a \emph{specified} output with one photon in each of \(n\) modes. At \(M=n\) that output has probability \(1/\binom{2n-1}{n}\) under uniform counts. A limit law proved only for uniform random counts would say little about this single output.
\end{statement}

The roles of \(c=1\) and \(c>1\) differ. A full unitary has constant limiting variance. A positive fraction of unused modes leaves a random lognormal variance even for the specified block. The aspect ratio is kept bounded throughout this part.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.2.\enspace The fourth moment and its low-frequency part}{II.2. The fourth moment and its low-frequency part}}\label{b14}

Put \(T=|F|^2\). Average \(T\) over rotations of the first \(n\) input modes, with \(U\) otherwise fixed, to obtain \(Q\). This is orthogonal projection in Haar \(L^2\) onto functions of the active plane and any remaining columns. In fact \(Q\) depends only on \(P=U I_{[n]}U^*\). It equals \(D_{M,n}\) times the probability of the specified output under the common-direction sampler. This sampler draws a uniform unit vector in the active plane and then draws \(n\) independent labels from its squared coordinates. Indeed, integrating the \(n\)-fold tensor power of the rank-one projector gives the normalized identity on the symmetric power, by irreducibility. Both \(T,Q\) have mean one.

Temporarily write the degree as \(r\ge2\). In two copies, the Pieri decomposition of \((\operatorname{Sym}^r\mathbb C^m)^{\otimes2}\) has one summand for each diagram \(\tau_j=(r+j,r-j)\), \(0\le j\le r\). Its dimension by the two-row Jacobi--Trudi formula is
\[
d_{m,j}=D_{m,r+j}D_{m,r-j}
\frac{(2j+1)(m-1)}{(r+j+1)(m+r-j-1)}.               \tag{A}
\]

For the weights, use the bidegree \((r,r)\) part of
\(\operatorname{Sym}^{2r}(\mathbb C^m\otimes\mathbb C^2)\), identifying the copies with two colours. The Cauchy decomposition pairs the summand for \(\tau_j\) with the weight-zero line for spin \(j\) on the two colours. The matrix element of a real colour rotation through \(\theta/2\) on that line is \(P_j(x)\), for \(x=\cos\theta\) and the Legendre polynomial normalized at 1. Indeed on the central monomial of \(\operatorname{Sym}^{2j}\) the coefficient is
\(\sum_{a=0}^j\binom ja^2((x-1)/2)^a((x+1)/2)^{j-a}\), and the determinant factor of the representation is one. Thus the coefficients of the Legendre expansion of a colour overlap are the traces of the input density on the summands.

A doubly occupied mode with one particle of each colour contributes \(x\). Let \(v\) have one particle in each of \(r\) different modes. The overlap for \(v^{\otimes2}\) is \(x^r\). Rodrigues' formula followed by \(j\) integrations by parts gives the weights
\[
w_j=\frac{2j+1}{2}\int_{-1}^1 x^rP_j(x)\,dx
=\begin{cases}
\dfrac{(2j+1)r!}{(r-j)!!(r+j+1)!!},&r-j\ \mathrm{even},\\
0,&r-j\ \mathrm{odd}.
\end{cases}                                                     \tag{B}
\]

Use \(r=n\) in (A) and (B). All sums in the rest of this section run over \(0\le j\le n\) with \(n-j\) even. Schur orthogonality in the full mode group gives
\[
\mathbb E T^2=\sum_j B_j,\quad
\mathbb E Q^2=\sum_j C_j,\qquad
B_j=\frac{w_j^2D_{M,n}^2}{d_{M,j}},\quad
C_j=\frac{w_j d_{n,j}D_{M,n}^2}{D_{n,n}^2 d_{M,j}}.              \tag{1}
\]
Indeed the two pure occupation vectors have the same two-copy weights \(w_j\). For \(Q^2\) the input is maximally mixed on \(\operatorname{Sym}^n\mathbb C^n\), with weights \(d_{n,j}/D_{n,n}^2\). The \(B_j\) are also the squared norms of the orthogonal components of the function \(F^2\) on the group.

Write \(s=M/(M+n)\). For \(j\le\sqrt n\log n\) the Stirling expansions of the same factorials give uniformly
\[
\begin{gathered}
\frac{d_{M,j}}{D_{M,n}^2}=(1+o(1))\frac{s(2j+1)}n e^{-sj^2/n},
\\
B_j=(1+o(1))\frac{2j+1}{sn}e^{-(1-s)j^2/n},\qquad
C_j=(1/2+o(1))B_j .
\end{gathered}\tag{2}
\]
For all \(j\) set \(x=j/n\), \(b=M/n\) and \(A(x)=(1+x)\log(1+x)+(1-x)\log(1-x)\). The log of \(B_j\) is
\(-n(1+b)A(x/(1+b))+O(\log n)\) by (5)--(6) there. The log of \(C_j/B_j\) is \(n[2A(x/2)-A(x)/2]+O(\log n)\le O(\log n)\). Hence both tails beyond \(\sqrt n\log n\) are smaller than every inverse power of \(n\) since \(b\) stays bounded and \(A(u)\ge u^2\). Riemann summation on one parity yields
\[
\mathbb E T^2\to\frac{(1+c)^2}{2c}=2e^w,\qquad
\mathbb E TQ=\mathbb E Q^2\to e^w.                    \tag{3}
\]
There is no inference from only two moments to a distributional law here.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.3.\enspace The fluctuation retained by averaging}{II.3. The fluctuation retained by averaging}}\label{b15}

We show
\[
Q\ \Longrightarrow\ L,\qquad
\mathbb E\|\nabla Q\|^2=o(n^2).                      \tag{4}
\]
Use the Hilbert--Schmidt metric and Haar measure. If \(c=1\), (3) gives \(Q\to1\) in \(L^2\). For \(c>1\) let \(p=n/M\), \(A=I_{[n]}-pI,\ B'=P-pI,\ T_j=\operatorname{Tr}((AB')^j)\). In limit constants use \(p=1/c\) and \(a=p(1-p)\). The paired trace limits in the two measures are
\[
\begin{gathered}
(T_j)_{1\le j\le k}\ \Longrightarrow\
\begin{cases}
(Z_j)_{1\le j\le k} & \text{under Haar},\\
(Z_j+m_j)_{1\le j\le k} & \text{under }Q\,d{\rm Haar},
\end{cases}
\\
Z_j\ \text{independent }N(0,j a^{2j}),\quad
m_j=\left(\dfrac{(1-p)a}{1+p}\right)^j.
\end{gathered}\tag{5}
\]
Here is a short proof of the first line of (5), spelling out the special case of Mingo, \'Sniady and Speicher's unitary second-order freeness~\cite{ref4} that is needed. Let \(B=U B_0 U^*\) with deterministic diagonal centered \(B_0\). In a product of traces of total degree \(d\) let \(\pi\) have one cycle per trace. Unitary integration gives terms indexed by \(\alpha,\beta\in S_d\),
\[
{\rm Wg}_M(\alpha^{-1}\beta)
\operatorname{Tr}_{\pi\alpha}(A)
\operatorname{Tr}_{\beta}(B_0),
\]
where \(\operatorname{Tr}_\sigma(C)\) is the product of the ordinary power traces for the cycles of \(\sigma\). This follows by expanding the \(d\) matrix entries of \(U\) and their conjugates. The integration matrix is the inverse of the permutation Gram matrix \(M^{\#(\alpha^{-1}\beta)}\) by projection onto the invariant tensors. For fixed \(d\), factoring out \(M^d\) leaves the identity plus \(O_d(M^{-1})\). Thus the diagonal inverse entries are \(M^{-d}(1+o(1))\) and the others \(O_d(M^{-d-1})\).

Centering kills every singleton in either trace permutation. Each can therefore have at most \(d/2\) cycles, with power traces \(O_d(M)\). The leading terms require \(\alpha=\beta\), with \(\alpha\) and \(\pi\alpha\) both fixed-point-free involutions. The union of these two matchings is a disjoint collection of alternating even cycles, allowing a doubled edge. Their product \(\pi\) has a pair of reversed equal-length cycles on each component. Conversely every pairing of two length-\(j\) cycles gives \(j\) choices, contributing \(j a^{2j}\). This is exactly the joint Gaussian moment formula. The same argument works with a rank \(n-1\) projection centered at its own trace fraction.

We also use its first-order consequence. The normalized trace of every reduced alternating word of centered polynomials in \(A\) and \(B\) tends to zero in probability. For cyclically alternating words the same permutation bounds give bounded second moments for the unnormalized trace, with the different centered factors in each cycle. If the two end factors are in the same algebra, cyclically combine them, separate the scalar part and use induction. In particular reduced words with different alternating sequences of algebras are orthogonal for the limiting trace inner product. This last assertion follows by multiplying one reversed word by the other and successively separating scalars at the join.

Here both centered matrices have limiting normalized second moment \(a\) and operator norm at most one.

Under \(Q\,d{\rm Haar}\) the observed direction \(\phi\) has independent uniform phases and squared coordinates Dirichlet with parameter two on the first \(n\) coordinates and one elsewhere. Given \(\phi\), \(P\) is uniform subject to containing \(\phi\). It is realized as \(P_0+v_0v_0^*\), where \(P_0\) is an independent uniform projection of rank \(n-1\) and \(v_0=(I-P_0)\phi/\|(I-P_0)\phi\|\). For any fixed matrix word \(K\) in \(A,P_0\), the conditional quadratic form \(\phi^*K\phi\) is \(M^{-1}\operatorname{Tr}[(I+A/(1+p))K]+o_{\mathbb P}(1)\) by the Dirichlet and phase second moments. Its conditional variance is \(O(\|K\|^2/M)\). Put \(C=I-P_0\), \(B_0=P_0-pI\). Then
\[
v_0^* A(B_0 A)^{j-1} v_0
=\frac{\operatorname{Tr}\big[C(I+A/(1+p))C\,A(B_0A)^{j-1}\big]}
{M(1-p)}+o_{\mathbb P}(1).
\]
For \(j\ge2\) the second word has at least two centered \(A\) factors and is orthogonal in the limiting normalized trace to every term of the first, which has at most one. For \(j=1\) the limit is \((1-p)a/(1+p)\) from the scalar parts of the two \(C\)'s. Shifting the centering of \(B_0\) to its exact trace fraction costs \(o_{\mathbb P}(1)\) in the original traces since the linear correction is a normalized trace of a reduced word and higher terms vanish. Expanding each trace at \(P_0+v_0v_0^*\), only the term using the new rank-one matrix at every position contributes to the shift. This proves (5).

Put \(s_j^2=j a^{2j}\). The sum of \(m_j^2/s_j^2\) is
\(-\log(1-((1-p)/(1+p))^2)=w\). In any joint subsequential limit, uniform integrability from (3) gives the conditional mean of \(Q_*\) on the first \(k\) Gaussian variables as
\[
\exp\left(\sum_{j\le k}\frac{m_jZ_j}{s_j^2}
-\frac12\sum_{j\le k}\frac{m_j^2}{s_j^2}\right).
\]
These means converge in \(L^2\) to a lognormal of second moment \(e^w\). Equation (3) and lower semicontinuity force equality in conditional Jensen for the infinite sequence. This proves the first assertion of (4) and gives a useful approximation. Given \(\epsilon>0\), there is a bounded smooth function \(\psi\) of finitely many \(T_j\), with bounded derivatives, such that \(\limsup\|Q-\psi\|_2\le\epsilon\). Indeed approximate the limiting likelihood ratio in \(L^2\) by a smooth truncation of a finite conditional mean and expand the squared error using (3) and the two laws in (5). At \(c=1\) take the constant one.

For the gradient assertion, \(\|\nabla T_j\|\le C_j'\sqrt M\) for each fixed \(j\), by differentiating the projection and using the Hilbert--Schmidt trace bound. Thus \(\|\nabla\psi\|_2=O_\psi(\sqrt M)\). Both \(Q,T\) belong to the matrix coefficients of \(\operatorname{Sym}^n\otimes\overline{\operatorname{Sym}^n}\), whose irreducibles have weights \((h,0,\ldots,0,-h)\), \(0\le h\le n\), by successive removal of traces in bidegree \((n,n)\). Equivalently this is the decomposition used in Lim, Appendix B~\cite{ref5}. The negative Laplacian has eigenvalues \(2h(M+h-1)\le2\Lambda\), \(\Lambda=n(M+n-1)\). For clarity, the Casimir at a weight \(\mu\) for this metric is \(\sum_j\mu_j(\mu_j+M+1-2j)\). It follows by evaluating the diagonal squares and the paired opposite matrix units on a highest weight vector. Hence
\[
\|\nabla Q\|_2^2
\le 2\Lambda\|Q\|_2\|Q-\psi\|_2+\|\nabla Q\|_2\|\nabla\psi\|_2 .
\]
Divide by \(\Lambda\), then send \(\epsilon\) down to zero. This proves (4).

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.4.\enspace The Gaussian fluctuation on top of the scale}{II.4. The Gaussian fluctuation on top of the scale}}\label{b16}\label{Haar98}

Write \(\Gamma(f,g)=\nabla f\cdot\nabla g\) with bilinear complex extension, and take \(\Delta\) nonpositive. Since \(-\Delta F=\Lambda F\), define
\[
A_0=\Gamma(F,\bar F)/\Lambda=(1+\Delta/(2\Lambda))T,\qquad
B_0=\Gamma(F,F)/\Lambda=(1+\Delta/(2\Lambda))F^2.
\]
We prove
\[
\|B_0\|_2+\|A_0-Q\|_2\to0.                  \tag{6}
\]
On the degree \((n+j,n-j)\) component of \(F^2\) the multiplier is \((n-j(j+1))/\Lambda\) by the Casimir formula. Thus \(\|B_0\|_2^2=\sum_j B_j(n-j(j+1))^2/\Lambda^2=o(1)\) by (2) and its tails. The multiplier on \(T\) is in \([0,1]\) by the preceding spectral bound. Hence \(\|A_0\|_2^2\le\mathbb E A_0T\). Integration by parts with \(F\bar F^2\) gives
\[
\mathbb E T^2=2\mathbb E A_0T+\mathbb E B_0\bar F^2 .
\]
The last term is \(o(1)\) by (3). Thus \(\limsup\|A_0\|_2^2\le e^w\). On the other hand, averaging over the input rotations commutes with the Laplacian by bi-invariance. Consequently
\[
\mathbb E A_0 Q
=\mathbb E Q^2-\|\nabla Q\|_2^2/(2\Lambda)\to e^w.
\]
Together with (3) this proves (6). At \(M=n\) this proof needs no trace CLT because \(Q=1\) identically.

\Needspace{6\baselineskip}
\section*{\texorpdfstring{II.5.\enspace Total variation by an exponential identity}{II.5. Total variation by an exponential identity}}\label{b17}

For a smooth real test \(h\) of absolute value at most one write \(\mu(q)=\int_0^\infty h(qs)e^{-s}ds\). For \(t>0,q>0\) solve
\[
q(g+t g_t)-t g=h(t)-\mu(q),\qquad
g(t,q)=\frac{e^{t/q}}{qt}\int_0^t(h(x)-\mu(q))e^{-x/q}\,dx .
\]
This extends smoothly at \(t=0\). Switching to the negative integral from \(t\) to infinity gives \(|tg|\le2\). The equation yields \(|g+tg_t|\le4/q\). For \(t\le q\) use the first integral to see \(|g|\le 2e/q\), and for \(t>q\) use the tail. Hence \(|tg_t|\le C/q\). Differentiating the exponential density gives \(|\mu'(q)|\le C/q\). Differentiating the first integral for \(t\le q\), and the shifted tail
\(-\int_0^\infty(h(t+y)-\mu(q)) e^{-y/q}dy/(qt)\) otherwise, gives \(|g_q|\le C/q^2\). None of these constants depends on the derivatives of the test.

Take \(q=Q+\epsilon\) with fixed \(\epsilon>0\). Integrate by parts using \(F\) and \(\bar F g(T,q)\) to obtain
\[
\mathbb E[Tg]=
\mathbb E\left[A_0(g+Tg_t)+B_0\bar F^2 g_t
+\bar F g_q\,\Gamma(F,Q)/\Lambda\right].
\]
In particular
\[
|\mathbb E h(T)-\mathbb E\mu(Q+\epsilon)|
\le 4\mathbb E\frac{\epsilon}{Q+\epsilon}
+\frac{C}{\epsilon}\big(\|A_0-Q\|_2+\|B_0\|_2\big)
+\frac{C}{\epsilon^2}
(\mathbb E TA_0)^{1/2}\frac{\|\nabla Q\|_2}{\sqrt\Lambda}.
\]
The cross term uses pointwise Cauchy--Schwarz followed by its integrated version. For fixed \(\epsilon\) the last two terms vanish. The mixture of exponentials of mean \(Q+\epsilon\) converges in total variation to the mixture of mean \(L+\epsilon\) by pointwise convergence of densities at \(t>0\) and Scheffé's lemma. The first term tends to \(4\mathbb E[\epsilon/(L+\epsilon)]\), which vanishes as \(\epsilon\downarrow0\) since \(L>0\) almost surely. The same scale continuity gives convergence of the limiting mixtures as \(\epsilon\downarrow0\). Smooth bounded tests suffice for total variation on the real line by regularity. This proves total variation convergence of the squared moduli. The law of \(F\) is rotation invariant by a row phase, so applying the common uniform phase kernel finishes the proof.

\Needspace{21\baselineskip}
\section*{Open question}\label{question}
\noindent\textit{Is the critical ratio \(c_*\) the root \(c_0\) of \((1+c)\log(1+c)-c\log c=2\)?}

The rank-one test in Part I approaches this value as the moment order tends to infinity. Equality would require controlling the permanent on every finite matrix ball up to that ratio. The scalar phase estimate gives this control only through \(3/2\).
\section*{Acknowledgments}
The author used ChatGPT for mathematical exploration, proof development, literature searches and preparation of the manuscript.

\end{document}